%% file: XVI.tex
\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,microtype,booktabs}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,bookmarksnumbered=true,pdflang={en}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{introtheorem}{Theorem}

\providecommand{\paragraph}[1]{\par\smallskip\noindent\textbf{#1}\enspace}
\newcommand{\bbQ}{\mathbb Q}
\newcommand{\bbZ}{\mathbb Z}
\allowdisplaybreaks[1]
\tikzset{base/.style={rectangle,rounded corners=2pt,draw=black!70,align=center,minimum height=12mm,text width=40mm,inner sep=2pt,font=\footnotesize},
ext/.style={base,dashed,draw=citeblue,fill=citeblue!3},
main/.style={base,fill=black!7,line width=0.9pt},
arr/.style={-{Stealth[length=1.6mm]},semithick,draw=black!75}}
\newcommand{\F}{\mathbb F}

\title[CM arcs for trinomial moments]{Real modular arcs for trinomial moments\\and counting in a fixed imaginary quadratic field}
\author{Santiago Pineda Montoya}
\address{Independent researcher, Colombia}
\email{sapinedamoscience@gmail.com}
\author{Vedran Men\dj{}u\v{s}i\'c}
\address{Independent researcher, Croatia}
\date{28 December 2026. Research manuscript (R10)}
\begin{document}
\begin{abstract}
A quadratic period multiplier defines a rational geodesic on which the correction to a real modular moment vanishes. We classify cancellation on regular real lifts and count primitive CM inputs with local conditions. On any compact segment, restricting to a single represented imaginary quadratic field changes the order of growth from the discriminant bound to its square root. We compute the leading constant by clearing the content of two quadratic forms. Any finite collection of rational geodesics admits infinitely many common imaginary quadratic fields, including an arithmetic progression of prime discriminants. Applied to the analytic continuation in our companion study this yields four cancelling families and one family with a positive correction. For finite sets of rational geodesics we count common imaginary quadratic fields by the square classes of the squared radii. Two integral CM values decide a missing endpoint and a removable summand. We enumerate all 3,654 branch inputs on the five open arcs through absolute order discriminant 10,000.
\end{abstract}
\maketitle
\tableofcontents
\section{Three questions about a real series}
A summable interval can continue beyond a branch point of its modular coordinate. The lift then leaves the imaginary axis. One must determine which period represents the series, where its first moment simplifies, and which of the resulting parameters are algebraic. The first question requires information about the integration cycle. We take that information from \cite[Theorems C and D]{real}. The other two questions lead to a plane in a space of quadratic forms.

\begin{introtheorem}\label{A}
On a regular real arc of a real Hauptmodul for a group of rational projective transformations, the reduced correction of a rational quadratic multiplier vanishes everywhere, at one CM point, or nowhere. For the five lifts in Table~\ref{arcs} the first four have full cancellation and the fifth has a strictly positive contribution to the right hand side. Every CM input is specified by its rational real part on these circles.
\end{introtheorem}
\begin{introtheorem}\label{B}
Let $J$ be a segment of positive length with compact closure on a rational geodesic in the upper half-plane. Fix a positive squarefree integer $d$. If the geodesic has even one CM point in $K=\bbQ(\sqrt{-d})$, then
\[
 \#\{\tau\in J\cap K: |\mathrm{disc}(\tau)|\le X\}
 = c(K,L)\,\ell(J)\sqrt X+O_{J,K}(X^{1/4}\log(2X)),
\]
where $\ell$ denotes hyperbolic length and $L$ is the saturated plane lattice defined below. The positive constant is a finite sum times an Euler factor. For fixed congruence conditions on the primitive form the same estimate holds with a modified constant, possibly zero, and an error constant also depending on the modulus. Every open segment meets infinitely many distinct such fields.
\end{introtheorem}

\begin{introtheorem}\label{shared}
For any finite collection of rational geodesics there is a reduced
residue class of primes $p$ for which the field $\bbQ(\sqrt{-p})$
meets every open segment of every geodesic in the collection.
On each compact segment of positive length the count has the
positive main term of Theorem~\ref{B}. For our five arcs, among all prime radicands $p$, this happens
exactly for $p\equiv47,143,167\pmod{168}$.
\end{introtheorem}

\paragraph{Credit and comparison.}
Rational geodesics and CM incidence have a substantial literature. Tamiozzo \cite[Proposition 3.3.7 and Remark 3.3.8(2)]{tam} gives the special-geodesic characterization and the norm criterion used below. Ross and Xue \cite[Theorem 1.1]{rx} already prove hyperbolic equidistribution for the aggregate CM count on every rational geodesic. We include an elementary normalization calculation because the content and the unit of height matter for this application. The single-field calculation imposes a square class on the discriminant before counting. In particular it does not follow by restricting an asymptotic to a positive proportion of all discriminants. We make no priority claim for counting rational points on conics. The trinomial identities use the modular and cycle calculations of \cite{sl,real}. Counts refer to lifts with a branch label, before any identifications of series by transformations.

\section{Where a quadratic multiplier cancels}
Write $\tau=u+iv$, $v>0$, and let $X(-\bar\tau)=\overline{X(\tau)}$. Assume $X$ separates the orbits of a discrete $\Gamma\subset\mathrm{PGL}_2^+(\bbQ)$, and work on a connected open real lift with no stabilizers or poles. Then $\tau=\gamma(-\bar\tau)$ for a unique element of $\Gamma$. Proper discontinuity makes that element locally constant and connectedness makes it constant. If its matrix has rows $(a,b),(c,e)$, clearing the denominator gives
$-c|\tau|^2+e\tau=-a\bar\tau+b$. Taking imaginary and real parts gives $e=a$ and
\[
 c|\tau|^2-2au+b=0 .
\]
This is a vertical line of rational abscissa or a circle of rational center and rational squared radius. These are the rational geodesics. A CM point here means an imaginary quadratic number. Equivalently $u$ and $|\tau|^2$ are rational, by its monic quadratic. On a circle one only needs $u\in\bbQ$. On a vertical line one tests $v^2\in\bbQ$.

Let $T=R(x)=X(\tau)$, $\theta=x\,d/dx$, $g^2=G(T)$, $Z=X'/(2\pi i T g)$. Primes on $X$ and $p$ refer to $\tau$, and on $G$ to $T$. On a regular branch assume
\[
 F=\rho Z p(\tau),\qquad J_1=\alpha F+\beta\theta F+Q/\pi .
\]
Here $F$ is an unweighted sum and $J_1$ its first moment in the series index. Use the logarithmic derivative $D=T\,d/dT$ and put
\[
 \lambda=(i/v-X''/X')T/X'+1+TG'/(2G),\qquad
 W=\beta(\theta\log R)\lambda-\alpha-\beta\theta\log\rho .
\]
Differentiate $Z$ before substituting the CM point. One obtains
\[
 D\log Z=TX''/(X')^2-1-TG'/(2G),\qquad
 (D+\lambda)(Zp)=Z(T/X')(p'+ip/v).
\]
The last two terms of $W$ remove the derivative of the prefactor and the undifferentiated moment term after addition. More explicitly,
\begin{equation}\label{res}
 \pi(J_1+WF)-Q=
 \frac{\rho\beta\,\theta\log R}{2vg}
 \bigl(p(\tau)-ivp'(\tau)\bigr).
\end{equation}
For $p(t)=p_0+p_1t+p_2t^2$ the last factor is exactly
$p_0+p_1u+p_2|\tau|^2$. This is the reduced correction. If the coefficients are rational, solving its vanishing together with the real-lift equation gives either coincident lines in the $(u,|\tau|^2)$ plane, an inconsistent pair, or a unique rational pair. Keep the last pair only if $|\tau|^2>u^2$ and the point is on the specified lift. This argument also handles a constant polynomial. Zeros of $\beta$, singular coordinates and changes of cycle must be checked separately. These distinctions are important at all three Fricke points below.

\section{A lattice of lifts and two different heights}
Write a CM point uniquely as the root in the upper half-plane of
$A\tau^2+B\tau+C=0$ with $(A,B,C)$ primitive integral, $A>0$. Set
\[
 q(A,B,C)=4AC-B^2,\qquad
 (A,B,C)=r\,\frac{(1,-2u,u^2+v^2)}{2v},\quad r=\sqrt q.
\]
The order discriminant is $-q$. Substitution of $u=-B/(2A)$ and $|\tau|^2=C/A$ turns the geodesic into one homogeneous linear equation. Its full integral kernel $L$ is saturated. Indeed, if an integer multiple is in the kernel, so is the vector. Thus coprimality in any integral basis of $L$ means precisely primitivity in three coordinates.

\begin{lemma}\label{area}
For a basis of $L$ let $M$ be the matrix of $q|_L$ with symmetric half cross terms. The coordinate area with $r\le1$ over $J$ is $\ell(J)/(2\sqrt{|\det M|})$.
\end{lemma}
\begin{proof}
Let $w$ be the displayed vector for $r=1$. Polarizing $q(w)=1$ gives $(w,dw)=0$. Substituting the three differentials yields
$4\,dA\,dC-(dB)^2=-(du^2+dv^2)/v^2$ on $w$. Thus on the plane the form on differentials is $dr^2-r^2d\ell^2$. The absolute determinant gives $\sqrt{|\det M|}\,dx\,dy=r\,dr\,d\ell$ in lattice coordinates $x,y$. Integrate first in $r$. In particular the plane has signature $(1,1)$.
\end{proof}

\begin{lemma}\label{vis}
For a bounded planar sector $S$ with piecewise smooth boundary, count primitive nonzero pairs in $Y S$ in one residue class $(a,b)\bmod m$, $Y\ge1$. The answer is zero if $\gcd(a,b,m)>1$. Otherwise it is
\[
 \delta_m\,\mathrm{area}(S)Y^2+O_{m,S}(Y\log(2Y)),\qquad
 \delta_m=\frac{1}{m^2\zeta(2)}\prod_{p\mid m}(1-p^{-2})^{-1}.
\]
\end{lemma}
\begin{proof}
A square grid of mesh $m$ in any translate gives the area divided by $m^2$ with error $O(1+Y/m)$, by covering the boundary by $O(1+Y/m)$ squares of comparable size. Remove the origin. Apply M\"obius inversion to the gcd of a nonzero pair. A divisor $j$ must be prime to $m$ and at most $O_S(Y)$, and the new residue is $j^{-1}(a,b)$. The errors sum to $O_{m,S}(Y\log(2Y))$. Extending the absolutely convergent main sum to infinity costs $O_S(Y)$. Multiplying the Euler factors gives the claim.
\end{proof}
Taking $Y=\sqrt X$, $m=1$, we recover the aggregate formula with leading term
$3\ell(J)X/(\pi^2\sqrt{|\det M|})$. Endpoints affect at most two lifts. This is the normalization of \cite{rx} in our coordinates. For a circle of radius $R_0$ the density is $R_0\,du/v^2$, by differentiating its equation. Sampling $u$ uniformly gives a different distribution.
\section{Fixing the field before counting}
\begin{proof}[Proof of Theorem~\ref{B}]
Take the primitive vector $e$ of a known point in the field, so $q(e)=d z_0^2$ with $z_0$ a positive integer. Take any nonzero integral $f\perp e$ in $L$. Put $k=-q(f)/q(e)>0$. Write the vector of any point on the chosen positive cone as $\alpha e+\beta f$. Then $\alpha>0$. A rational ray has field $K$ exactly when $1-k(\beta/\alpha)^2$ is a rational square. Take the positive square root $w$ and put $t=(\beta/\alpha)/(1+w)$. Solving back gives
\[
 \frac{\beta}{\alpha}=\frac{2t}{1+kt^2},\qquad
 w=\frac{1-kt^2}{1+kt^2},\qquad |t|<1/\sqrt k.
\]
This is a bijection, including $t=0$. The strict inequality removes the duplicate parametrization on the other side of the conic.

Write $t=n/m$ with $m>0$, $(m,n)=1$. Choose $D>0$ integral with $Dk$ integral and set
\[
 V(m,n)=D\bigl((m^2+kn^2)e+2mn f\bigr),\quad
 H(m,n)=D(m^2-kn^2).
\]
Let $g$ be the gcd of the two coordinates of $V$ in the basis of $L$. The primitive point has $q=d z_0^2H^2/g^2$. We need to control $g$ even at primes dividing the change of basis. Let $j$ be the absolute determinant of the matrix with columns $e,f$ in this basis. Its adjugate shows that $g$ divides both
$j(Dm^2+Dk n^2)$ and $2jDmn$. For a prime of valuation $a$ on $D$ and $b$ on $Dk$, the valuation of the gcd after removal of $j$ is at most
$v_p(2)+a+b$. To see this, if $m,n$ are units use the second expression. If $p\mid m$ and the two terms in the first have unequal valuations, their minimum is at most $b$. In case of equality $a+2v_p(m)=b$ use the second expression. The case $p\mid n$ gives minimum at most $a$, or $b+2v_p(n)=a$. A zero coordinate is covered by the first expression. Consequently
\[
 g\mid M_0=2jD(Dk).
\]
This bound lets us compute $g$ by the gcd with $M_0$ on each locally primitive residue class $s$ of $(m,n)$. To prescribe $V/g\bmod l$ use $M=lM_0$ instead. Division is unambiguous since the change of $V$ on the class is divisible by $lg$.

Let $S$ be the sector $m>0$, $t\in t(J)$, $H\le1$. On the normalized hyperbola the coordinates in the orthogonal frame are
$( (1+kt^2)/(1-kt^2),2\sqrt k\,t/(1-kt^2))$.
Its hyperbolic distance element is $2\sqrt k\,|dt|/(1-kt^2)$ by Lemma~\ref{area}. The Jacobian of $(m,t)\mapsto(m,mt)$ is $m$. Hence
\[
 \mathrm{area}(S)=\int_{t(J)}\frac{dt}{2D(1-kt^2)}
                 =\frac{\ell(J)}{4D\sqrt k}.
\]
On class $s$ the dilate has scale $Y_s$ with $Y_s^2=g_s\sqrt X/(z_0\sqrt d)$. Lemma~\ref{vis} gives the stated error and
\begin{equation}\label{constant}
 c(K,L)=\frac{\delta_M}{4D z_0\sqrt{kd}}\sum_{s\ \mathrm{allowed}}g_s .
\end{equation}
With no restrictions at least the residue of $(1,0)$ occurs. With restrictions the sum is zero exactly for an empty list. This also proves hyperbolic equidistribution within a represented field, even with the indicated congruences. Since $|\mathrm{disc}(\tau)|=|D_K|f_\tau^2$, a conductor bound $f_\tau\le Y$ gives a linear main term in $Y$.

Finally the aggregate count on a compact subsegment of positive length grows linearly in $X$. Finitely many fields contribute only $O(\sqrt X)$, proving the last assertion.
\end{proof}

\paragraph{A simultaneous application.}
The two level-two arcs have a common initial interval. For the field $\bbQ(\sqrt{-7})$ choose coordinates $(C,-B)$ on $A=2C$, so $q=8C^2-B^2$. We may take $e=(1,1)$ and $f=(1,8)$, with $k=8$, $j=7$, $D=z_0=1$. Thus a modulus of $112$ suffices. Both series are obtained from every parameter of this field on the common interval. Their rates and summands need not agree. For instance the point $t=0$ gives $u=1/4$, and $x=8$ on VII-2a. This is the specialization giving Sun's VII1 in \cite{real}.

\section{The five lifted intervals}
\begin{table}[ht]\centering\small
\caption{The bounds in $u$ are preliminary. Impose the $x$ stop as well.}\label{arcs}
\begin{tabular}{@{}llccl@{}}\toprule
Line & $|\tau|^2$ & $u$ & $x$ & reduced factor\\\midrule
VII-2a & $1/2$ & $(0,1/2)$ & $(2+2\sqrt2,\infty)$ & $0$\\
VII-2b & $1/2$ & $(0,1/2)$ & $(1/4,d_*)$ & $0$\\
VIII-6 & $1/6$ & $(0,13/50)$ & $(3,\infty)$ & $0$\\
VII-14b L & $(8u-1)/14$ & $(1/4,1/3)$ & $(1/2,a_*)$ & $0$\\
VII-14b R & $(14u-3)/14$ & $(1/3,1/2)$ & $(a_*,c_*)$ & $1-3u$\\\bottomrule
\end{tabular}
\end{table}
Here $a_*=(1+2\sqrt2)/7$, $d_*,c_*$ are respectively the first strict convergence endpoints near $0.280343713$ and $1.671735730$ isolated in \cite[Section 4]{real}. Let
$T_n(b,c)=[y^n](y^2+by+c)^n$. Use $a_n=z^n\prod_{j=1}^3T_n(b_j,c_j)$ and $F=\sum a_n$, $J_1=\sum n a_n$. For line VII take the first pair $(2,1)$ and repeat the pair listed below twice:
\[
\begin{array}{c|c|c}
 & (b,c)& z\\ \hline
2\mathrm a&(2-x,2)&x/[4(1+x)(2+x)^2]\\
2\mathrm b&(1,-(3x-1)^4/[3(4x-1)(6x-1)^2])&
  3x(4x-1)(6x-1)^2/[(3x+1)^2(12x^2-1)]\\
14\mathrm b&(1,x^2(2x-1)^2/[(x-1)^2P])&
 -x(x-1)^2P/[(2x+1)(5x^2-1)^2]
\end{array}
\]
Here $P=7x^2-2x-1$. For VIII-6 put $B_0=(3-x)(9+x)$, use $(1-x,1)$ and twice $(B_0,9B_0)$, with $z=x/[B_0(x+3)^4]$.
The pullbacks $R$ in order VII-2a, VII-2b, VIII-6, VII-14b are
\[
 \frac{x^4}{4096(1+x)^2},\quad
 \frac{x^6}{(1-12x^2)^2},\quad
 \frac{x^2}{(x+9)(5x+9)},\quad x^2.
\]
All are increasing on the specified intervals. The normalization of $X$, $G$, $\rho,\alpha,\beta,Q$ is that of \cite[Sections 2--3 and Theorems C and D]{real}. The functions are also evaluated directly by \texttt{arcs.py} in the supplement.

\begin{proof}[Completion of Theorem~\ref{A}]
For the first three rows the multiplier is $(1-\ell\tau^2)/(1+N_w)$ with $(\ell,N_w)=(2,7),(2,17),(6,5)$ respectively. Substitution in \eqref{res} gives zero. In the last two rows take $p(t)=7t^2-4t+1/2$ on the left and its negative on the right. Thus the last reduced factor is $-(7|\tau|^2-4u+1/2)=1-3u$. With the branch choices $\rho=i(1-5x^2)\sqrt{(1+2x)/(2x-1)}$, $g=i\sqrt{-G}$ and $\theta\log R=2$ the full right hand side is
\[
 Q+\frac{(5x^2-1)\beta(3u-1)}{v\sqrt{-G}}
       \sqrt{\frac{1+2x}{2x-1}} .
\]
The sign is positive since $\beta=(2x+1)(5x+3)(5x^2-1)P/[7(x+1)(3x+1)(19x^3-x^2-3x+1)]>0$ for $x>a_*$. Algebraicity of the modular weight uses the CM derivative calculation of \cite{real}. This last invocation is essential. Rationality of $u$ alone gives no algebraicity statement about a derivative of an arbitrary analytic function.
\end{proof}

On the imaginary lift of IX-6 the multiplier is $(2-6\tau^2)/9$. Here the reduced correction vanishes only at $v^2=1/3$, the lift with $N=2$. The other admissible $N$ require the correction. A real component carrying the constant multiplier $1$ has no reduced zero. A complete inventory of other contours would require their actual multipliers. The classification applies once a contour is known.
\subsection{One field on many arcs}
\begin{proof}[Proof of Theorem~\ref{shared}]
A vertical line of rational abscissa meets every imaginary
quadratic field densely. On a circle with rational centre $h$
and positive rational squared radius $r$, incidence with
$K=\bbQ(\sqrt{-d})$ is equivalent to
\[
                  r\in N_{K/\bbQ}(K^\times).
\]
Indeed write $\tau=h+a+b\sqrt{-d}$ with $a,b\in\bbQ$, $b>0$.
The equation is $a^2+db^2=r$. A rational solution with $b=0$
also suffices. Multiply the element by
$(1+t\sqrt{-d})/(1-t\sqrt{-d})$ as $t$ varies over $\bbQ$.
These norm-one factors are dense on the unit circle by the
rational parametrization, so every upper segment is reached.

Let $S$ consist of the odd primes occurring in the numerators or
denominators of the squared radii in lowest terms. Choose primes
$p\equiv-1\pmod{8\prod_{\ell\in S}\ell}$, infinitely many by
Dirichlet's theorem. The discriminant of $K=\bbQ(\sqrt{-p})$
is $-p$. Every $\ell\in S$ splits since $-p$ is a nonzero
square modulo $\ell$, and $2$ splits since $-p\equiv1\bmod8$.

We give the ideal argument turning splitting into a rational norm.
The class group has odd order. Indeed conjugation inverts ideal
classes. If a class equals its conjugate, represent it by a
fractional ideal $I$ with $\overline I=\alpha I$. Then
$\alpha\bar\alpha=1$ by taking ideal norms. Write
$\alpha=\gamma/\bar\gamma$ using $\gamma=1+\alpha$ if
$\alpha\ne-1$ and $\gamma=\sqrt{-p}$ otherwise. The ideal
$\gamma I$ is fixed by conjugation. In its unique factorization,
split prime factors occur in conjugate pairs, inert primes are
principal and the only ramified prime is $(\sqrt{-p})$. Thus
the class is trivial. Finiteness of the class group gives the
odd-order assertion. For a prime ideal above any of the split
rational primes $\ell$, let $j$ be the odd order of its class.
Its $j$th power has a generator of norm $\ell^j$. Dividing the
generator by $\ell^{(j-1)/2}$ gives norm $\ell$. Multiplying
and dividing such elements realizes all the squared radii.
Theorem~\ref{B} now applies separately on each segment.

For Table~\ref{arcs} the squared radii are
$1/2,1/2,1/6,1/98,1/28$. Thus splitting at $2,3,7$ suffices.
Primes $p\equiv47\bmod168$ work because $-p$ is congruent to
$1,1,2$ modulo $8,3,7$, respectively. The field for $p=47$
itself has elements of norms $2,3,7$ given by
\[
 \frac{5+\sqrt{-47}}6,\qquad
 \frac{1+\sqrt{-47}}4,\qquad
 \frac{4+\sqrt{-47}}3 .
\]
For the converse, the four squared radii generate $2,3,7$
modulo rational squares. Indeed invert $1/2$ and $1/6$ and
divide the resulting $6$ by $2$. Inverting $1/28$ and dividing
by $4$ gives $7$. Every nonzero rational square is a norm.
Thus each of $2,3,7$ must be a norm. If $p\equiv1\bmod4$, the
norm equation for $3$ gives $x^2+p y^2=3z^2$ with relatively
prime integers $x,y,z$. Modulo four this forces all three even,
a contradiction. The primes $p=2,3,7$ are excluded because,
respectively, $7,2,3$ are inert, and an inert prime has even
valuation in every rational norm.

For the remaining primes $p\equiv3\bmod4$, all three primes
$2,3,7$ are unramified and therefore must split. Conversely
splitting suffices by the odd-class-number argument above.
The three tests give $p\equiv7\bmod8$, $p\equiv2\bmod3$ and
$p\equiv3,5,6\bmod7$, respectively. Combining them gives exactly
the three residue classes asserted. In particular the density
among primes is $3/\varphi(168)=1/16$ by the prime number theorem
in arithmetic progressions.
\end{proof}

\input{fields}
\section{Two CM decisions at apparent singularities}
\begin{proposition}\label{ends}
On VIII-6 the exact upper limit is $u=1/4$, excluded. On VII-14b R include $u=3/7$, with $x=1$, by continuity.
\end{proposition}
\begin{proof}
The primitive triples are $(6,-3,1)$ and $(14,-12,3)$ with discriminants $-15,-24$. For the first triple the norm is $1/6$ and the real part is $1/4$. For the second they are $3/14$ and $3/7$, as required on the right arc. We need integrality so that an approximate equality never decides inclusion. Put $J_N=1/X_N$. The functions in \cite{sl,real} are
\[
 J_6=a+81/a+14,\quad a=(\eta_1\eta_2/(\eta_3\eta_6))^4,
 \qquad J_{14}=9+1/h+8h,\quad h=(\eta_2\eta_{14}/(\eta_1\eta_7))^3
\]
where $\eta_j=\eta(j\tau)$. They are invariant under the full Atkin--Lehner group, holomorphic in the upper half-plane and have integral Laurent expansions at infinity by the product formula. For squarefree $N$ every cusp is an Atkin--Lehner image of infinity. If $\gamma\in\mathrm{SL}_2(\bbZ)$ sends infinity to that cusp, its Atkin--Lehner representative adjusted on the left by $\Gamma_0(N)$ is $\gamma\left(\begin{smallmatrix}r&s\\0&t\end{smallmatrix}\right)$ for integers $r,s,t$, $r/t>0$. Thus $J_N(\gamma\tau)$ is obtained by a rational affine substitution. All coefficients are algebraic integers. The orbit polynomial over $\Gamma_0(N)\backslash\mathrm{SL}_2(\bbZ)$ has coefficients holomorphic away from the cusp and hence polynomial in $j$. Successively cancelling principal parts by powers of the monic Laurent series of $j$ shows these polynomials have algebraic integral coefficients. Since a singular modulus $j$ is integral, so are our two values.

We spell out rationality. The pair is $(\mathbb C/(\bbZ+\bbZ\tau),\langle1/N\rangle)$. The endomorphism $A\tau$ preserves the lattice since $A\tau^2=-B\tau-C$. It generates the maximal order in both cases and preserves the subgroup since $N=A$. The function is defined over $\bbQ$ by its rational expansion at the rational cusp. Every conjugate evaluates it on another elliptic curve with that maximal order and a stable cyclic subgroup. For the ideal description compare \cite[Part I]{gz}. Over $\mathbb C$ the lattice is a fractional ideal up to scaling. A stable cyclic subgroup of squarefree order corresponds at each prime to an ideal of that norm, by passing to the overlattice. Dualizing a prime isogeny replaces that ideal by its conjugate and changes the source lattice by its inverse. The other component is unchanged since the isogeny induces an isomorphism there.

For $-15$ the prime $3$ ramifies and $2$ splits. For $-24$ the prime $2$ ramifies and $7$ splits. There are two ideal classes in each case, from the reduced forms $(1,1,4),(2,1,2)$ and $(1,0,6),(2,0,3)$ respectively. The ramified ideal is nonprincipal since the principal forms do not represent $3$ in the first case or $2$ in the second. The ramified involution interchanges lattice classes preserving the prime choices. The split involution interchanges those choices. The four pairs form one orbit. This proves rationality and hence integrality over $\bbZ$ with rational values.

The products with the bounds below give $4.99<J_6<5.01$ and $0.99<J_{14}<1.01$. Thus $J_6=5$ and $J_{14}=1$. Monotonicity of the lift in \cite[Theorem C]{real} and $1/R=5+54/x+81/x^2$ prove the first assertion. In the second case $z$ vanishes while $zc\to-1/48$. In
$T_n(1,c)=\sum_{j\le n/2}n!c^j/((n-2j)!(j!)^2)$
the product $z^nT_n^2$ retains only the top term for $n=2m$ and vanishes for odd $n$. Including the central binomial gives $a_{2m}=\binom{4m}{2m}\binom{2m}m^2/2304^m$. In a real neighbourhood of $1$ with $x\ne1$, the majorant
$4(\sqrt{|z|}+2\sqrt{|zc|})^2$ tends to $1/3$. After shrinking,
its $n$th power is at most $2^{-n}$. Since $\sum n2^{-n}$ is
finite, both moments commute with the limit. The value $z=0$
stored in the table at this input always refers to this sequence
of limiting summands.
\end{proof}
\section{Reproducing the count}
Write $|\tau|^2=2hu+s$. Let $m_*>0$ be the smaller endpoint value of $2hu+s-u^2$ on the preliminary interval. Concavity gives $4A^2m_*\le q$. Loop through $1\le A\le\sqrt{10000/(4m_*)}$, all integers $-B$ in $2A I$, and $C=-hB+sA$. Test integrality, primitivity and $q\le10000$. Independently, for reduced $u=a/b$, $b\mid2A$, the least $A$ is the least common multiple of the denominators of $2u$ and $2hu+s$. This recovers the same candidate sets.

Use Taylor jets through degree two in the shift of $2\pi i\tau$. Euler's paired pentagonal terms through index $25$ leave exponents at least $1001$. With $|q_{\rm Fourier}|<0.58$ the discarded absolute sum for each coefficient before the prefactor is bounded by $3(14\cdot1001)^2(0.58)^{1001}<10^{-185}$ by a geometric bound. Multiply by the exponential prefactor with its two derivatives. The checks use complex balls and a separate eta routine. If the jet of $X$ has coefficients $T_0,T_1,T_2$, the derivative part of $\lambda$ is $(1/(2\pi v)-2T_2/T_1)T_0/T_1$. Invert $R$ by the positive quadratic solution, a square root, or for VII-2b by bisection of $x^3+12\sqrt{T_0}x^2-\sqrt{T_0}$, strictly increasing on $x>0$. Each cut has certified sign. Proposition~\ref{ends} applies before division.

For a real pair let $s(b,c)=|b|+2\sqrt c$ for $c\ge0$ and $s(b,c)=\sqrt{b^2-4c}$ otherwise. The angular integral gives $|a_n|\le r^n$ for $r=|z|\prod s(b_j,c_j)$. Use the strict cells of \cite[Section 4]{real}. The initial run at $r<0.72$ sums directly by
\[
 (n+1)T_{n+1}=(2n+1)bT_n-n(b^2-4c)T_{n-1},\quad T_{-1}=0,\ T_0=1.
\]
After $M$ terms the weighted tail is bounded by
$r^M((M+|W|)/(1-r)+r/(1-r)^2)$. The discrepancy from the predicted multiplier divided by $\pi$ plus this tail is below $10^{-23}$ on the direct tests.
\begin{center}\small
\begin{tabular}{@{}lrrrrr@{}}\toprule
Branch& Candidates&In arc&Discriminants&Fields&Direct sums\\\midrule
VII-2a&943&943&719&687&943\\
VII-2b&943&662&567&544&662\\
VIII-6&466&441&384&366&441\\
VII-14b L&944&944&495&478&944\\
VII-14b R&791&664&571&464&664\\\midrule
Total or union&4087&3654&1425&1231&3654\\\bottomrule
\end{tabular}
\end{center}
For $d=7$ on the level-two circle the contents $1,4,7,8,28,56$ occur with multiplicities $5376,1344,768,1344,192,192$ modulo $112$ among locally primitive pairs. The sum in \eqref{constant} is $43008$ and $c=7/(\pi^2\sqrt{56})$. The VII-2a arc has eight lifts of this field in the stated range, of which four survive the VII-2b cut. For $d=47$ the counts
on the five open arcs in table order are $3,2,2,2,4$. Explicit
real parts in the same order are $5/12,3/68,1/84,19/68,17/42$.
The corresponding absolute discriminants are
$47,2303,1175,47,47$. The three occurrences of discriminant
$47$ represent three branch-labelled inputs.

\input{residual}
\input{higher}
\input{matches}
\input{realizations}
\par\smallskip\noindent\textbf{Open question.}\enspace Which of the distinct normalized sequences become equivalent
under algebraic changes of variable or transformations of
hypergeometric functions? A proof for the chosen lift does
not classify integration contours on other real components,
or establish priority for an individual evaluation.

\section{Code and reproducibility}
The complete R10 archive, including the manuscript sources, code, input data and reference outputs, is deposited at \href{https://doi.org/10.5281/zenodo.25706167}{DOI 10.5281/zenodo.25706167}. The material for this study is in \path{Code/XVI/}. The principal entry points are \path{Code/XVI/arcs.py}, \path{Code/XVI/direct_all.py}, \path{Code/XVI/named_check.py}, \path{Code/XVI/cpu8.py}. The archive README and \path{Code/check_R10.sh} describe the cross-paper checks. Finite computational checks do not by themselves prove the geometric or motivic assertions.
The versioned public equation catalogue, including proof locations and status, is available in the \href{https://github.com/sapinedamo/supercongruences-atlas/tree/7eef4391721ea52598e247036ce3455978398a38/catalog/seven-lines/evaluations}{Supercongruences Atlas (Seven Lines)}. The DOI archive supplies the remaining study-specific materials.

The original series and the axis catalogue are documented in \cite{sl,cat}. The separate supplement, directory \texttt{XVI}, contains \texttt{arcs.py}, \texttt{independent.py} and \texttt{CM\_arcs\_R6.csv}. The exact key is the branch and primitive triple. Decimal columns are approximations. The \href{https://github.com/sapinedamo/supercongruences-atlas/tree/7eef4391721ea52598e247036ce3455978398a38/catalog/seven-lines/evaluations}{expanded index} gives the proof location and the direct check length of each presentation. Classifying transformations, testing other cycles and treating noncompact segments are separate problems.

\end{document}

%% file: fields.tex
\section{All common fields and the rank of the squared radii}
The discriminant cutoff in Theorem~\ref{B} counts different orders in a fixed field. We now count the fields themselves, allowing the conductor to grow without a bound. This distinction changes the growth law again.

Let $r_1,\ldots,r_b$ be positive squarefree integers giving a basis over $\F_2$ for the group generated by the squared radii in $\bbQ^\times/\bbQ^{\times2}$. Rational vertical lines impose no restriction. Write $S$ for the primes dividing $2\prod r_i$, $M=8\prod_{\ell\in S,\ \ell>2}\ell$, and
\[
 G=(\bbZ/M)^\times,\quad
 H=\bigcap_i\ker\chi_{r_i}\subset G,\quad
 \delta=|H|/|G|=2^{-b}.
\]
Here $\chi_r$ is the quadratic character of $\bbQ(\sqrt r)$. Its conductor divides $M$. Independence follows since the product attached to a nontrivial square class is a nonprincipal character. Let $e$ range over squarefree products of primes in $S$. Define the finite sets
\[
 C_e=\{a\in H:(-ea,r_i)_\ell=1
                     \text{ for every }i\text{ and }\ell\in S\},
\]
where $(\ ,\ )_\ell$ is the Hilbert symbol. These tests are independent of the unit representative of $a$ since units congruent to one modulo an odd prime, or modulo eight at two, are local squares.

\begin{theorem}\label{allfields}
Write a positive squarefree radicand uniquely as $d=en$ with $n$ prime to $M$. The field $\bbQ(\sqrt{-d})$ meets all the geodesics exactly when every prime factor of $n$ belongs to $H$ modulo $M$ and $n\bmod M\in C_e$. The number of such $d\le Y$ is
\[
 \frac{C_H}{|H|}\left(\sum_e\frac{|C_e|}{e}\right)
 Y(\log Y)^{\delta-1}+O\bigl(Y(\log Y)^{\delta-2}\bigr),
\]
where
\[
 C_H=\frac1{\Gamma(\delta)}
 \lim_{s\downarrow1}(s-1)^\delta
 \prod_{p\bmod M\in H}(1+p^{-s})>0 .
\]
\end{theorem}
\begin{proof}
For each $r_i$, a rational norm is equivalent to isotropy of
$x^2+d y^2-r_i z^2$, since over the reals a nonzero solution has $z\ne0$. By Hasse--Minkowski \cite{Serre} the local tests are necessary and sufficient. At infinity they hold by positivity. At a prime outside $S$ both entries of the symbol are units unless the prime divides $n$. The odd-prime formula gives $1$ in the first case and $(r_i/p)$ in the second. At the remaining places we have exactly the tests defining $C_e$. Norms form a group containing all rational squares. Testing a basis therefore suffices. This proves the equivalence.

For the asymptotic let $f$ be the squarefree indicator supported on integers whose prime factors reduce into $H$. For a character $\psi$ of $G$, the prime mean of $f\psi$ is $|G|^{-1}\sum_{a\in H}\psi(a)$ by the prime number theorem in progressions. It is $\delta$ for characters trivial on $H$ and zero otherwise. We detail the analytic input to specify the constant. In the Euler product for $f\psi$, expand the prime coefficient as
\[
 {\bf1}_H(p)\psi(p)=\delta\sum_{\chi\in H^\perp}(\chi\psi)(p)
 \quad(p\nmid M).
\]
After extracting $\prod_{\chi\in H^\perp}L(s,\chi\psi)^\delta$ the logarithmic remainder is absolutely convergent locally in $\Re s>1/2$, since it starts at $p^{-2s}$. The finitely many fixed characters admit a common zero-free region of the usual logarithmic shape, shrinking its constant for any real exceptional zero. This is the fixed-modulus Selberg--Delange setting \cite{Ten,LM}. Its first term is the regular factor at one divided by $\Gamma$ of the prime mean, with error $O(Y(\log Y)^{\delta-2})$ for the principal contribution. At mean zero the first term vanishes by $1/\Gamma(0)=0$ and the error is $O(Y(\log Y)^{-2})$. The coefficients have absolute value at most one and the same majorant $f$ throughout. For the trivial restrictions to $H$ the entire series equals the untwisted series. Its regular factor is nonzero by the product factorization and positive by the real limit.

Character inversion gives the same main constant $C_H/|H|$ on every residue of $H$, since $|H^\perp|=|G|/|H|$. Sum over $C_e$ at $Y/e$ and replace $\log(Y/e)$ by $\log Y$ with the stated error, as the set of $e$ is fixed. Positivity also requires a nonempty set. The residue $-1$ belongs to $C_1$ because the characters are even and the first Hilbert entry is a square.
\end{proof}
\begin{corollary}\label{composite}
For the five arcs take $M=168$. All common fields, including composite squarefree radicands, are characterized as follows. Every prime divisor of $d$ must lie in
\[
 H=\{1,25,47,121,143,167\}\pmod{168}.
\]
An odd number must lie in $\{47,143,167\}$. Their count up to $d\le Y$ is asymptotic to $(C_H/2)Y/(\log Y)^{7/8}$.
\end{corollary}
\begin{proof}
The basis is $2,3,7$. If $3\mid d$ then $2$ is a nonsquare unit at the ramified prime $3$. If $7\mid d$ then $3$ is a nonsquare unit at $7$. Each contradicts the corresponding odd-prime symbol. If $2\mid d$, put $-d=2w$ with $w$ odd. For $r=3,7$ the symbol $(2w,r)_2$ has exponent
$(w-1)(r-1)/4+(r^2-1)/8$ modulo two. The two exponents differ by one. Thus $e=1$. For odd $d$ the tests at two require $-d\equiv1\bmod 8$ by testing first $3$ and then $2$. At $3,7$ they require $-d$ a square unit. The three character kernels away from $168$ give the displayed $H$ by quadratic reciprocity. Its residues with $d\equiv7\bmod8$ are precisely $47,143,167$, and each passes both odd tests. Membership in this half of $H$ is the stated parity condition. Theorem~\ref{allfields} gives the constant.
\end{proof}

\paragraph{Returning to all seven series.}
Every field in Corollary~\ref{composite} also gives infinitely many points on the imaginary lift of every original real cusp germ. Indeed $\tau=i t\sqrt d$ with $t$ positive rational is dense along that axis and one can take $t$ arbitrarily large. The inverse branches and strict convergence are available near the cusp by \cite{sl,real}. There the parameter of the modular input is the positive rational $N=\ell d t^2$. This observation concerns the general CM derivative formula. The integer grid imposes a further restriction. The simultaneous condition for the five arcs is unchanged if one also requires all seven original germs. No equality of their periods is implied.

\paragraph{Check for composite radicands.}
The script \texttt{fields.py} compares direct Hilbert symbols with the residue criterion on all $60{,}794$ positive squarefree integers through $100{,}000$. There are $609$ successes, including $19$ composite radicands. The first composite is $9071=47\cdot193$. Only eleven fields actually occur on all five arcs in the table cut off by order discriminant at $10{,}000$. The finite table can miss a represented field on a particular interval because the required conductor is too large.

%% file: residual.tex
\subsection{A direct check even near the boundary}
The slowest rows cannot be treated by naive interval iteration
at fixed precision. Near the boundary an enclosure can grow even
when the exact coefficients stay small. We use a residual test
to cover all $867$ rows omitted by the first cutoff and recheck
the faster rows with the same implementation.

For one pair write $s=s(b,c)>0$, $B=b/s$ and
$D=(b^2-4c)/s^2$. The series $H=(1-2Bt+Dt^2)^{-1/2}$ has
coefficients $T_n(b,c)/s^n$ of absolute value at most one by
the angular bound. Starting at $p_{-1}=0,\ p_0=1$, keep dyadic
midpoints $p_n$ of the normalized trial steps and enclose
\[
 e_n=(n+1)p_{n+1}-(2n+1)Bp_n+nDp_{n-1}.
\]
The check is on $e_n$, not on the precision of the midpoint.
For $P=\sum p_nt^n$ and $E=\sum e_nt^n$, the inhomogeneous
first-order equation gives
\[
 (1-2Bt+Dt^2)P'-(B-Dt)P=E,\qquad
 P-H=H(t)\int_0^t H(u)E(u)\,du .
\]
These identities may equally be used modulo the last known
power. If $|e_n|\le\epsilon$ for $0\le n<M$, the coefficient
of $t^{k-1}$ in $HE$ has modulus at most $k\epsilon$ for
$k\le M$. Integration cancels $k$, and the final convolution
bounds the error at index $n$ by $n\epsilon$.

Put $R=z\prod s_i$ and $r=|R|$. Sum the trial products with
weight $(n+W)R^n$ up to $n=M-1$. The total error in addition
to the interval radius of this sum is at most
\[
 ((1+M\epsilon)^3-1)
 \left(\frac{|W|}{1-r}+\frac r{(1-r)^2}\right)
 +r^M\left(\frac{M+|W|}{1-r}+\frac r{(1-r)^2}\right).
\]
Indeed the first factor expands the three perturbations of
numbers of modulus at most one. The last two summand slots
coincide by their defining formulas and can use the same trial
sequence. The check in \texttt{direct\_all.py} uses
$\epsilon=2^{-152}$. The limiting row is summed with its even
coefficients instead. For all $3654$ inputs, summing a total of
$5{,}995{,}616$ index positions, at most $196{,}519$ in any row,
the discrepancy including errors is below $10^{-23}$.
The separate \texttt{named\_check.py} evaluates the predicted
multipliers of the $17$ additional rows before comparing with
their sums. Together with the axis tests this covers all
$7308$ presentations. The inequalities are checks at the stated
precision. The exact identities use the continuation and CM
theorems of \cite{sl,real}.

%% file: higher.tex
\section{Polarized corrections in every degree}\label{higher}
The expression in \eqref{res} is evaluation of a binary quadratic with one argument conjugated. This interpretation separates two questions. Given a period polynomial, when does it cancel? Which polynomials occur as periods of actual integration cycles? We solve the first for every degree.

Write $p(z)=P(z,1)$ with $P$ a binary form of degree $m$ over $\bbQ$. Let $\mathcal P$ be its symmetric multilinear polarization normalized by its diagonal. For $0\le j\le m$ set
\[
 C_jp(z)=\mathcal P((z,1)^{m-j},(\bar z,1)^j)
 =\sum_{h=0}^j\frac{\binom jh}{\binom mh}
   \frac{p^{(h)}(z)}{h!}(\bar z-z)^h .
\]
Powers in the first expression count slots. Indeed replacing $j$ slots by $(z,1)+(\bar z-z)(1,0)$ gives the binomial coefficients, and differentiating the diagonal determines the multilinear values. For $m=2,j=1$ this gives exactly $p-ivp'$. More generally, for $0\le j<m$ with $\delta_k=\partial_z+k/(z-\bar z)$,
\[
 C_{j+1}p=\frac{-(z-\bar z)}{m-j}
 \left(\partial_z-\frac{m-j}{z-\bar z}\right) C_jp .
\]
This follows by varying each of the remaining $m-j$ slots, using $(z-\bar z)(1,0)=(z,1)-(\bar z,1)$. Moving the powers of $z-\bar z$ through the derivatives gives $C_jp=(-1)^j(z-\bar z)^j(m-j)!\,\delta_{-m+2j-2}\cdots\delta_{-m}p/m!$.

\begin{theorem}\label{polarized}
On a rational geodesic the dimension of the space of identically cancelling binary forms is the number of $0\le k\le m$ such that
\[
 [t^k](1+t)^{m-j}(1-t)^j=0.
\]
When the restriction is not identically zero, all CM zeros are obtained by factoring a single rational polynomial of degree at most $m$. There are at most $\lfloor m/2\rfloor$ in the upper half-plane. In middle degree $m=2s$, $j=s$, the kernel has dimension $s$.
\end{theorem}
\begin{proof}
For a vertical line of abscissa $h$ put $\sigma(z)=2h-z$. For a circle of centre $h$ and squared radius $r$ put $\sigma(z)=h+r/(z-h)$. Write the corresponding rational matrix as $A$. On the geodesic $A(z,1)^t$ is $(\bar z,1)^t$ times a scalar which never vanishes in the upper half-plane. Thus
\[
 Q(z)=\mathcal P((z,1)^{m-j},(A(z,1)^t)^j)
\]
has rational coefficients and degree at most $m$, with the same zeros there on the geodesic. In the nonzero case keep precisely the upper roots of its imaginary quadratic factors that pass the geodesic and segment tests. Distinct such points require distinct factors. A zero on an interval forces $Q=0$.

Over the real splitting field of the endpoints, diagonalize $A$ with eigenvalues $\lambda,-\lambda$, $\lambda\ne0$. Conjugating the form by the same change of basis, the $k$th monomial $X^{m-k}Y^k$ has multiplier
\[
 \lambda^j\binom mk^{-1}\sum_a(-1)^a\binom ja\binom{m-j}{k-a}.
\]
This counts how many of its $Y$ slots were among the transformed slots. The rational kernel dimension is unchanged by extension of scalars. These are the binary Krawtchouk coefficients, up to normalization \cite{kr}. For $m=2s,j=s$ the polynomial is $(1-t^2)^s$, proving the last assertion.
\end{proof}

In the middle case only odd exponents belong to the kernel in endpoint coordinates. If an original quadratic cancels identically, it is a multiple of $XY$ there. Its $s$th power therefore cancels in the middle exactly for odd $s$, provided the original is nonzero. For $m=4,j=1$ only $k=2$ vanishes. For $m=9,j=2$ the zeros are $3,6$. Thus taking products without checking the polarization can reverse a cancellation. The existence of the corresponding geometric cycles is extra information.

\begin{proposition}\label{geoequiv}
Two complete rational geodesics are related by a positive rational projective transformation exactly when the square classes of their squared radii coincide, with class one assigned to vertical lines. The five supporting geodesics, counted with their labels, give three classes $2,6,7$.
\end{proposition}
\begin{proof}
A rational projective map preserves the splitting field of the unordered pair of endpoints, including a split pair. For two circles of the same class, translate the first centre to the second and dilate around it by the positive rational ratio of radii. A split pair can be moved to $0,\infty$ by a rational map, changing the sign if necessary. The radii squared in the order of the five intervals are $1/2,1/2,1/6,1/98,1/28$. Their classes are $2,2,6,2,7$.
\end{proof}
After clearing denominators such a substitution gives an isogeny of elliptic curves by commensurability of the period lattices. It need not respect the two chosen segments, a prescribed level structure or a marked period. Conversely two individual CM points in the same imaginary quadratic field are related by a positive rational affine substitution, since the ratio of their imaginary parts is positive rational and the real parts are rational. Thus a pointwise match does not force a match of complete geodesics.

%% file: matches.tex
\section{Which summands actually coincide?}\label{matches}
Call two presentations equal term by term when their unweighted sequences $(a_n)$ agree and the shifts $W$ agree, in the convention $\sum(n+W)a_n=C/\pi$, $a_0=1$. One may also compare the weighted sequences after division by their nonzero constant term $W$. A change of modular variable can be much less restrictive than either test.

\begin{theorem}\label{finitepairs}
Take the $3637$ grid lifts of \cite{cat}, the $3654$ arc lifts above and the $17$ remaining named presentations specified below. The $7308$ presentations give exactly $7302$ distinct unweighted sequences and exactly $7302$ distinct normalized weighted sequences. The two partitions agree. Outside the displayed pairs every class is a singleton.
\[
\begin{array}{cll}
 &\text{reference presentation}&\text{second presentation}\\ \hline
1&\mathrm{VII}\!-\!14b,\ N=9,-&\mathrm{VII}\!-\!2b,\ (6,-4,3)\\
2&\mathrm{VII}\!-\!2b,\ N=47,-&\mathrm{VII}\!-\!14b\ R,\ (70,-52,11)\\
3&\mathrm{VII}\!-\!2b,\ N=59,-&\mathrm{VII}\!-\!14b\ R,\ (98,-68,13)\\
4&\mathrm{VII}\!-\!14b,\ N=7,+&\mathrm{VII}\!-\!14b\ L,\ (98,-56,9)\\
5&\mathrm{VII}\!-\!2a,\ N=15,+&\mathrm{VII}\!-\!2a,\ x=2+4\sqrt2/3\\
6&\mathrm{IX}\!-\!6,\ \mathrm{N15}&\mathrm{IX}\!-\!6,\ N=7,\ \mathrm{large}
\end{array}
\]
Triples are primitive $(A,B,C)$, with $B<0$. This counts presentations in a finite selection, with no assertion of priority or inequivalence under transformations of sums.
\end{theorem}
\begin{proof}
The additional rows are N1, N2, N4, N5, N9, N12, N15, Sun VII7, N16, the larger Sun VII2 parameter, VII-2a at $N=5$ and the six large inverses of IX-6 at $N=2,\ldots,7$. The remaining named points are already grid or arc lifts. The identity VII1 is at $(2,-1,1)$ on VII-2a, the level-two example with $\sqrt{21}$ at the same triple on VII-2b and the level-six example with $\sqrt5$ at $(6,-2,1)$.

For separation use the two numbers
\[
 r_1=z\prod_i b_i,\qquad r_2=r_1(1+W)/W.
\]
These are the terms at $n=1$ in the two normalizations. At $x=1$ on VII-14b both values are zero by the even-series limit. The calculation \texttt{separate.py} uses the interval algorithms above at $170$ decimal digits, checks $0\notin W$, and replaces each displayed pair of intervals by its hull. For each column it sorts the resulting $7302$ intervals by midpoint and verifies strict separation of each upper endpoint from the next lower endpoint. This excludes every further coincidence, even if one compares just one of the two sequences. An interval overlap alone would not establish a match.

For row 5 normalize $T_n(b,c)$ to $b^nT_n(1,c/b^2)$. Both parameters give $(c/b^2,zb^2)=(9/16,1/49)$ and $W=5/24$ by the two-branch computation in \cite{real}. In row 6 substitute $x=(5\pm\sqrt{21})/4$, whose product is $1/4$. Both give the two noncentral factors $T_n(86/7,1)$ and $T_n(2/7,1)$ and base $49/7744$. The input $X_6=1/896$ is Theorem D of \cite{sl} at $(6,7)$. The resultant test below at level six and discriminant $-168$ independently selects $Y-896$. Inserting $\lambda=13/90$ from the same theorem into the IX-6 shift gives $131/735$ at either root, reducing modulo $4x^2-10x+1$.

For rows 1--4 both sides have the form $\binom{2n}{n}T_n(1,c)^2z^n$. We give details of the exact certificate \texttt{coincide.py}. Put $Y=1/X_\ell$ and $J=j(\tau)$. For squarefree $\ell=2,14$ form
\[
 P_\ell(Y,J)=\prod_{d\mid\ell}(J-j(d\tau)).
\]
The coefficients are invariant under the full Atkin--Lehner group. Indeed the vertices of a cyclic squarefree isogeny are the quotients by the unique subgroups of orders $d\mid\ell$, and reversing a prime edge permutes those vertices. Equivalently each prime involution toggles the corresponding divisor bit by the dual isogeny. The coefficients have no interior poles. There is a single cusp on the plus quotient, and $Y$ is its simple-pole coordinate. The coefficient of $J^{\#\{d\}-k}$ is a polynomial of degree at most the sum $L$ of the $k$ largest divisors, read off by successively subtracting $Y^L,\ldots,1$ with the required leading coefficients. The code uses the integral series of $qY$ and $qj=E_4^3q/\Delta$ through more than $\sum_{d\mid\ell}d$ terms.

For each primitive discriminant $\Delta_0$ take the resultant in $J$ with the Hilbert class polynomial of $\Delta_0$. Its coefficients are checked independently by multiplying the $J-j(\tau)$ over reduced primitive forms with complex balls, isolating one integer per coefficient, using the classical complex multiplication theorem \cite{cox}. Substitute $Y=1/x^2$ at level fourteen and $(1-12x^2)^2/x^6$ at level two. Clear denominators and factor. Evaluation on the certified $x$ interval excludes all but one factor. As checks, the factors in the order of the two columns are
\[
\begin{array}{c|l}
1&17x^2+14x+1,\quad28x^2-4x-1\\
2&5184x^4-864x^3-684x^2+156x+1,\\
 &279x^4-96x^3-70x^2+16x-1\\
3&3888x^3-2124x^2+288x+1,\quad225x^3-135x^2+7x-1\\
4&65x^4+24x^3-18x^2-8x+1\quad\text{on both sides}.
\end{array}
\]
For each rational parameter $f=A/B$ equal to $c$ or $z$, check coprimality of $B$ with the selected factor $P$ and take $\operatorname{Res}_x(P,A-yB)$. The two intervals single out the same irreducible factor in $y$, of respective degrees $2,4,3,2$. Its derivative interval excludes zero on their joint hull. The mean-value theorem now gives equality of each parameter. In particular the first pair comes from two different orders of discriminants $-504$ and $-56$.

Finally the algebraic shifts coincide without having to reconstruct a derivative from rounded decimals. If they differed, subtraction of the two evaluations would make $\pi F$ algebraic, where $F=\sum a_n$ on the original grid. This argument also applies to the smaller inverse in pair 6, using its original transfer on the initial component, independently of the value of its shift. Here $F$ is a nonzero algebraic multiple of $X'_\ell/(2\pi i X_\ell)$ by the grid transfer formula. The sixth power of the latter divided by the modular discriminant is a modular function with algebraic Fourier coefficients, and hence has algebraic value at these regular CM points. For an algebraic elliptic model with period lattice $\omega(\bbZ+\tau\bbZ)$ the lattice discriminant formula therefore gives $F=\alpha(\omega/\pi)^2$ for nonzero algebraic $\alpha$. The algebraic independence of $\pi$ and a nonzero CM period by Chudnovsky \cite{chu} excludes this. So the shifts and then the right sides agree. This also explains why two analytic proofs can encode the very same weighted sum.
\end{proof}

\paragraph{A field count independent of the matching test.}
The three classes modulo $168$ give respectively $13809,13887,13901$ primes up to $10^7$, hence $41597$ distinct fields of the prime-radicand form meeting all five arcs. The recorded CUDA filters and a separate sieve of Eratosthenes in \texttt{cpu\_check.py} agree. The classification comes from Theorem~\ref{shared}, not from the cutoff.

%% file: realizations.tex
\section{Which local conditions can occur together?}
Let $G_v=\bbQ_v^\times/\bbQ_v^{\times2}$ and let $R_v$ be the
span of the positive squared radii in $G_v$. Vertical lines
contribute nothing. Orthogonality uses the Hilbert symbol.
\begin{theorem}\label{freeplaces}
For a finite set $S$ of primes containing two and all primes
of odd valuation in any squared radius, the possible tuples of
local classes of $-d$ for fields incident with all the prescribed
open segments are precisely $\prod_{v\in S}R_v^\perp$.
Each occurs infinitely often even with just one prime factor
of $d$ outside $S$. Splitting at $v$ is forced exactly when
$R_v=G_v$.
\end{theorem}
\begin{proof}
Necessity is the norm test. Given admissible representatives
$D_v$, let $a$ be the product of the primes of $S$ where $D_v$
has odd valuation. Require an auxiliary prime $p$ outside $S$
to have the local unit square class of $-D_v/a$ at every place
in $S$. After removing even valuations, prescribe a unit modulo
eight or a nonzero residue modulo the odd prime. The Chinese
remainder theorem and Dirichlet's theorem supply infinitely many
$p$. For every squared radius $r$, the Hilbert symbol $(-ap,r)$
is trivial on $S$, at infinity by positivity and at all other
places except possibly $p$ by the odd unit formula. Reciprocity
handles $p$. Take $d=ap$ and apply the norm criterion used in
Theorem~\ref{allfields}. A single rational point gives density
on the conic by projection. Nondegeneracy of the local pairing
\cite[Chapter III]{Serre} proves the last claim.
\end{proof}

\paragraph{A common obstruction with a K3 lattice.}
At two the classes $2,3,7$ of Corollary~\ref{composite} span
$G_2$. The last two generate all four odd unit classes and the
first has odd valuation. Hence $-d$ is a square at two for
every common field. Equivalently $d\equiv7\bmod8$.
Now take a rank-one Picard jump of the five-row model of
\cite{det} with the same square class. Its rational decomposition is
\[
 U^2\perp\langle-2\rangle^3=T\perp\langle-2d\rangle .
\]
If $T$ contained two hyperbolic planes, cancellation would
represent $d$ by three rational squares. Clearing denominators
gives an integer $dz^2$ represented by three squares. While
$z$ is even all three entries must be even by reduction modulo
four, so divide by four. For odd $z$ the residue seven modulo
eight is impossible. Conversely a three-square representation
embeds the indicated line into the negative three-space,
giving two planes in its complement by Witt extension.
Thus all common fields lie on the excluded side of this
particular two-plane test. Sharing $d$ gives no identification
of K3 fibres with points of an arc and no counterexample to
algebraicity.

For prime radicands through $10^8$ the residues $47,143,167$
give $120107,119976,120013$ primes, or $360096$ in total.
A CUDA wheel count with PrimeLabCUDA and an independent
Eratosthenes sieve in \texttt{cpu8.py} give identical results.
These finite counts are separate from the proof for unrestricted
radicands.

\section{Realizing the polarized forms}
The kernel in Section~\ref{higher} has a geometric realization
on powers of elliptic curves, without a new source of periods
for each $m$. The relevant cycles here are Betti cycles.

\begin{theorem}
For $E_z=\mathbb C/(\bbZ+z\bbZ)$, every rational binary form
$P$ of degree $m$ is represented by a rational locally constant
middle cycle on $E_z^m$ over the marked upper half-plane.
All $C_jp$ are its periods against the ordered external products
of $m-j$ copies of $dw$ and $j$ copies of $d\bar w$.
The symmetric tensor summand admits a relative algebraic
projector. For $m>0$ no nonzero vector of this summand is flat
and single valued over any finite cover of a modular curve.
\end{theorem}
\begin{proof}
Mark the oriented cycles $B,A$ with periods $z,1$. Write
$p(z)=\sum_{k=0}^m p_kz^k$. For every subset $I$ of size $k$
take the ordered product cycle with $B$ in $I$ and $A$ elsewhere,
and sum with coefficient $p_k/\binom mk$. Evaluation with no
conjugation gives $p(z)$. With conjugated slots this evaluates
the unique symmetric polarization on the indicated arguments,
by multilinearity and the diagonal formula. The external
product convention integrates in the order of the factors.

Over a fine modular curve use the degree-one Chow projector of
the universal elliptic curve, obtained by removing the two
zero-section projectors. For a completely relative formula,
one can instead take $(1-[-1])/2$ on each factor, which is
an idempotent by the group law and has exactly this Betti image.
Compose the product of the latter projectors with
$\sum_{\sigma}\operatorname{sgn}(\sigma)\Gamma_\sigma/m!$.
They commute. In degree one the permutation sign is cancelled
by the cohomological sign, giving the ordinary symmetric tensors.
A finite-index subgroup contains powers of both triangular
translations. Invariance under these powers implies invariance
under both unipotent groups by polynomial dependence. In
binary degree $m>0$ their fixed lines are the powers of opposite
coordinates, with zero intersection. This proves the global
obstruction, including after a finite cover by restriction
away from the branch locus.
\end{proof}

\paragraph{Even degrees on a marked K3 ray.}
Suppose the moving period has rational independent coefficient
vectors $v_0,v_1,v_2$ and is
$f(z)(v_0+zv_1+z^2v_2)$ with $f$ nonvanishing on a chart.
This includes the rational models of \cite{wilson}. The
three dual rational functionals exist by linear algebra and
are represented by Betti cycles by duality. On the $s$-fold
product every $0\le k\le2s$ is a sum of $s$ integers in
$\{0,1,2\}$. The corresponding external products give
$f^sz^k$. Thus every rational polynomial of degree at most
$2s$ occurs after removing this common frame. Conjugating
entire K3 factors does not give arbitrary conjugations of
individual elliptic slots without an additional comparison.
Nor does this argument place every such cycle on a prescribed
real integration contour.

\paragraph{A convergent family at every power of the period.}
For any finite list of weighted evaluations indexed by
$i=1,\ldots,s$ let $a_{i,n}$ include $z_i^n$ and set
$b_{i,n}=(n+W_i)a_{i,n}$. The single outer sum
\[
 \sum_{k\ge0}\ \sum_{n_1+\cdots+n_s=k}
        \prod_i b_{i,n_i}=\frac{\prod_i C_i}{\pi^s}
\]
admits a uniform truncation rule. Set $r=\max r_i<1$ and
$K=\prod_i\max(1,|W_i|)$. Each diagonal is bounded by
$Kr^k\binom{k+2s-1}{2s-1}$ by extracting the coefficient in
$(1-t)^{-2s}$. At $M$ with $\eta=r(M+2s)/(M+1)<1$ the
tail is at most the bound at $M$ divided by $1-\eta$, by
the decreasing ratio. This proves absolute convergence and
justifies regrouping. These are products of established
evaluations, counted separately from primitive series.